\documentclass[12pt]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,mathtools,amsthm}
\usepackage[letterpaper,top=2cm,bottom=2cm,left=2.5cm,right=2cm]{geometry}
\usepackage[affil-it]{authblk}
\usepackage{enumitem,etoolbox}
\usepackage[
  backend=biber,style=alphabetic,sorting=nyt,maxnames=99,giveninits=true,
  doi=true,url=false,isbn=false,eprint=true
]{biblatex}
\AtBeginBibliography{\rightskip=0pt plus 1.5em\relax}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\hypersetup{
  pdftitle={Global regularity for periodic De Gregorio flows with a unique zero of positive strain},
  pdfauthor={Zhenyu Sun},
  pdfsubject={Periodic De Gregorio equation and global regularity},
  pdfkeywords={De Gregorio equation, Hilbert transform, vortex stretching, subcritical moments, 35Q35, 76B03, 35B65, 35B44, 42A50}
}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\T}{\mathbb{T}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathcal{Q}}
\newcommand{\B}{\mathcal{B}}
\newcommand{\Pot}{\mathcal{R}}
\newcommand{\Zp}{\mathcal{Z}_+}

\DeclareMathOperator{\sgn}{sgn}

\DeclareMathOperator{\arccot}{arccot}
\DeclareMathOperator{\pv}{p.v.}

\title{Global regularity for periodic De Gregorio flows\\with a unique zero of positive strain}
\author{Zhenyu Sun}
\date{December 8, 2026}

\begin{document}
\maketitle

\begin{abstract}
We prove global smoothness for the periodic De Gregorio equation when the smooth mean-zero initial vorticity has exactly one zero of positive Hilbert strain. This removes the vanishing-slope hypothesis of the first paper. In particular, every smooth mean-zero profile whose only zeros are two sign-changing points generates a global solution, regardless of their separation or orders of vanishing. At a simple crossing the critical cotangent moment diverges logarithmically. We use moments of order $\beta<2$ centered at the moving minimum of a primitive of $-\omega$. The conserved vorticity slope determines the coefficient of $(2-\beta)^{-1}$ as $\beta$ tends to two. A quadratic damping estimate for the oscillation of the primitive then bounds the strain along the characteristic where finite-time breakdown would have to occur.
\end{abstract}

\begingroup
\small
\makeatletter
\patchcmd{\l@section}{1.0em}{0.42em}{}{}
\makeatother
\tableofcontents
\endgroup
\clearpage

\section{Introduction and main results}\label{sec:introduction}

On $\T=\R/(2\pi\Z)$ the De Gregorio equation for the real vorticity $\omega$ and velocity $u$ reads
\begin{equation}\label{eq:DG}
 \partial_t\omega+u\partial_x\omega=(\partial_x u)\omega,\qquad
 \partial_x u=H\omega,\qquad \int_\T u\,dx=0.
\end{equation}
The last condition fixes the velocity gauge. We use Lebesgue measure $dx$ on $\T$ and the periodic Hilbert transform
\begin{equation}\label{eq:H}
 H(e^{inx})=-i\sgn(n)e^{inx},\qquad
 Hg(x)=\frac1{2\pi}\pv\int_\T g(y)\cot\frac{x-y}{2}\,dy,
 \qquad \sgn(0)=0.
\end{equation}
We write $q=H\omega=u_x$ for the strain and $\Lambda=H\partial_x$ for the Fourier multiplier with symbol $|n|$.

De Gregorio introduced the transport term in~\eqref{eq:DG} to study its effect on vortex stretching in the Constantin--Lax--Majda model~\cite{ConstantinLaxMajda1985,DeGregorio1990,DeGregorio1996}. Okamoto, Sakajo, and Wunsch studied the family in which the transport coefficient varies~\cite{OkamotoSakajoWunsch2008}. On the line, solutions can blow up from H\"older data and even from smooth compactly supported data~\cite{ElgindiJeong2020,ChenHouHuang2021}. On the circle, Chen constructed blowup examples in $C^\alpha$ for each $0<\alpha<1$~\cite{Chen2025}. The global regularity problem for general smooth periodic data remains open.

For a real mean-zero $w\in C^\infty(\T)$ define
\begin{equation}\label{eq:positivezero}
 \Zp(w)=\{x\in\T:w(x)=0,\ Hw(x)>0\}.
\end{equation}
The first paper in this series proved global regularity when $\Zp(\omega_0)=\{a_0\}$ and $\omega_0'(a_0)=0$~\cite[Theorem~1.1]{Sun2026I}. Its proof uses a cotangent-squared moment at the characteristic issued from $a_0$. When $\omega_0'(a_0)<0$, that moment is already infinite at the initial time. We treat this case by taking moments of order just below two.

\begin{theorem}[Global regularity]\label{thm:main}
Let $\omega_0\in C^\infty(\T)$ be real-valued and have zero mean. Suppose that for some $a_0\in\T$,
\begin{equation}\label{eq:mainhyp}
 \Zp(\omega_0)=\{a_0\}.
\end{equation}
Then~\eqref{eq:DG} has a unique solution $\omega\in C^\infty([0,\infty)\times\T)$ with $\omega(0,\cdot)=\omega_0$.
\end{theorem}

The condition concerns the strain at the zeros. The remaining zero set can include intervals, and profiles satisfying~\eqref{eq:mainhyp} can have arbitrarily many sign changes (Section~\ref{sec:examples}). When the only zeros are two crossings, the sign of the strain at each follows from the extremum principle for a periodic primitive of $-\omega_0$.

\begin{corollary}[Two crossings]\label{cor:two}
Let $\omega_0\in C^\infty(\T)$ be real-valued with zero mean. If its zero set consists of two points and $\omega_0$ changes sign at both, its solution is globally smooth. The criterion places no further restriction on the separation or orders of vanishing of the crossings.
\end{corollary}

\begin{corollary}[Parametrization of profiles with two simple zeros]\label{cor:diffeomorphism}
A smooth real-valued mean-zero profile on $\T$ has exactly two zeros, both simple, if and only if it has the form
\begin{equation}\label{eq:diffeo-data}
 \omega_0(x)=-A\phi'(x)\sin\phi(x),
\end{equation}
where $A>0$ and $\phi:\R\to\R$ is a smooth lift of an orientation-preserving circle diffeomorphism, so $\phi(x+2\pi)=\phi(x)+2\pi$ and $\phi'>0$. Each such profile generates a global smooth solution of~\eqref{eq:DG}.
\end{corollary}

Profiles with exactly two zeros, both simple, form an open subset of the smooth mean-zero profiles in the relative $C^1$ topology. Indeed, small $C^1$ perturbations preserve strict monotonicity near either zero, opposite signs at the ends of each neighborhood, and a positive lower bound for $|\omega_0|$ on their complement. The distortion $\max\phi'/\min\phi'$ in~\eqref{eq:diffeo-data} can be arbitrarily large.

\paragraph{Related work.}
Jia, Stewart, and \v{S}ver\'ak proved stability results near the sinusoidal equilibria~\cite{JiaStewartSverak2019}. Lei, Liu, and Ren studied perturbations of equilibria and proved global existence for sign-definite data with $\sqrt{|\omega_0|}\in H^1$~\cite{LeiLiuRen2020}. For odd data of one sign on a half-period, Chen proved global regularity for $H^1$ data under an origin bound and a weighted derivative condition~\cite[Theorem~2]{Chen2025}. Hou, Qin, and Song proved global existence for the generalized equation for odd data of one sign on a half-period under an endpoint bound and a strain condition at interior zeros~\cite[Theorem~4.1]{HouQinSong2026}. Their result at the De Gregorio parameter includes smooth odd profiles strictly negative on the open half-period. Theorem~\ref{thm:main} permits asymmetric profiles whose sign may change within either semicircle.

\subsection{The moment at a simple crossing}\label{subsec:strategy}

The primitive $f=Hu$ satisfies $f_x=-\omega$. The characteristic $a(t)$ from $a_0$ follows its unique global minimum, and $\gamma=-\omega_x(t,a(t))=-\omega_0'(a_0)\ge0$. Write $\B(t)=\max_\T f(t,\cdot)-\min_\T f(t,\cdot)$, and put
\begin{equation}\label{eq:Qbeta-intro}
 \Q_\beta(t)=-\int_{-\pi}^{\pi}\sgn(x)\,
 \omega(t,a(t)+x)\left|\cot\frac{x}{2}\right|^\beta\,dx,
 \qquad 1<\beta<2.
\end{equation}
The first paper used the critical moment $\Q_2$ when $\gamma=0$. At a simple crossing, $\gamma>0$ and $\Q_2$ diverges logarithmically. In stereographic coordinates the two tails of the nonnegative primitive $f(t,a(t)+x)-f(t,a(t))$ both have leading term $2\gamma/r^2$. Consequently $(2-\beta)\Q_\beta(t)\to8\gamma$ at each smooth time.

Chen combined a subcritical moment with a multiple of $(2-\beta)\|\omega\|_1$ and used its limiting behavior to continue odd solutions~\cite[Lemmas~5.1 and~5.4]{Chen2025}. For general data the vorticity can change sign on either semicircle. The increment $f(t,a(t)+x)-f(t,a(t))$ is nonnegative on both sides. Section~\ref{sec:subcritical} uses this fact to control the error in the moment derivative by $C(2-\beta)(\B^2+\Q_\beta^2)$. To absorb the $\B^2$ term, Section~\ref{sec:amplitude} compares the flux potential at the minimum and the maximum of $f$. The comparison yields
\begin{equation*}
 D^+\B\le-c_0\B^2+C_0\Q_\beta^2
 \qquad (3/2\le\beta<2),
\end{equation*}
where $D^+$ denotes the upper right Dini derivative. The sum $\Q_\beta+\lambda_0(2-\beta)\B$ then obeys a Riccati inequality with coefficient $C_*(2-\beta)$. If the maximal time were finite, conservation of $\gamma$ would allow us to choose one exponent at a late smooth time and bound the strain at $a(t)$ up to the maximal time. Section~\ref{sec:globalproof} gives this argument.

\section{Pressure and the flux at an extremum}\label{sec:pressure}

We record the identities from the first paper that enter the estimates below. All spatial profiles in this section are smooth and real. Since $u_x=H\omega$ and the mean of $\omega$ is zero,
\begin{equation}\label{eq:primitive-relations}
 f=Hu,\qquad f_x=-\omega,\qquad q=-\Lambda f,\qquad \omega=-\Lambda u.
\end{equation}
Integrating~\eqref{eq:DG} in space shows that $\frac{d}{dt}\int_\T\omega\,dx=2\int_\T\omega H\omega\,dx=0$.

Define the pressure and the mean-zero flux potential by
\begin{equation}\label{eq:pressure}
 P[u]=-uu_{xx}-H(uHu_{xx}),\qquad
 \Pot=\tfrac12\Lambda^{-1}(q^2-\omega^2).
\end{equation}
Here $\int_\T(q^2-\omega^2)\,dx=0$ because $H$ is an $L^2$ isometry on functions of zero mean. For $u(x)=\sum_{n\in\Z}u_n e^{inx}$ and $T_k(x)=\sum_{n\ge k}u_ne^{inx}$ the pressure has the expansion
\begin{equation}\label{eq:pressure-tails}
 P[u](x)=2\sum_{k\ge1}(2k-1)|T_k(x)|^2.
\end{equation}
This is the $p=2$ tail-square identity of Bauer, Kolev, and Preston~\cite[Theorem~17]{BauerKolevPreston2016}, in the normalization of~\cite[Lemma~2.1]{Sun2026I}. If the sum vanishes at one point, the differences $T_k-T_{k+1}$ show that all positive Fourier coefficients vanish. Thus $P[u]>0$ for nonconstant real $u$.

Cotlar's identity $H(\omega q)=(q^2-\omega^2)/2$ and $\partial_x\Lambda^{-1}=-H$ give $\partial_x\Pot=\omega q$. Applying $H$ to~\eqref{eq:DG} gives the strain equation
\begin{equation}\label{eq:strain}
 (\partial_t+u\partial_x)q=\tfrac12(q^2-\omega^2)-P[u].
\end{equation}
For the quantitative comparison with the degenerate case we also use the bound~\cite[Proposition~2.2]{Sun2026I}
\begin{equation}\label{eq:fluxbound}
 |\Pot(x)|\le\kappa P[u](x),\qquad
 \kappa=\frac{4\log2-1}{3}.
\end{equation}

The present argument needs the size of the flux at the extrema. If $z$ is a critical point of $f$, set $h_z(x)=f(z+x)-f(z)$ for $0<x<2\pi$. Equations~(22)--(23) in the proof of~\cite[Proposition~2.3]{Sun2026I} give
\begin{equation}\label{eq:positivekernel}
 \Pot(z)=\frac1{2\pi^2}\int_0^{2\pi}\!\int_0^{2\pi}
 h_z(x)h_z(y)\,K\!\left(\frac{x-y}{2}\right)\,dx\,dy,
\end{equation}
where
\begin{equation}\label{eq:K}
 K(d)=\frac{\sin d-d\cos d}{4\sin^3d}\quad(0<|d|<\pi),
 \qquad K(0)=\frac1{12}.
\end{equation}
The derivation of the integral uses only $f'(z)=0$. In particular, $h_z(x)=O(\min(x,2\pi-x)^2)$ makes the integral absolutely convergent at the two corners where $|x-y|$ approaches $2\pi$. For $0<d<\pi$ the numerator is $\int_0^d s\sin s\,ds>0$. Thus $K$ is positive and even. At a global extremum $h_z$ has one sign, so $\Pot(z)\ge0$. Section~\ref{sec:amplitude} uses quantitative bounds for the same kernel.

\section{The moving minimum and its two tails}\label{sec:zeros}

Let $[0,T_*)$ be the maximal smooth existence interval for~\eqref{eq:DG}. The continuation criterion states that if $T_*<\infty$, then $\int_0^{T_*}\|\omega(t)\|_\infty\,dt=\infty$~\cite[\S2.6]{JiaStewartSverak2019}. Let $X(t,\alpha)$ be the flow of $u$ with $X(0,\alpha)=\alpha$. Its Jacobian $J=\partial_\alpha X$ and $y=J^{-1/2}$ satisfy
\begin{equation}\label{eq:transportflow}
 \omega(t,X)=\omega_0(\alpha)J,\qquad J_t=q(t,X)J,\qquad
 y_t=-\tfrac12 q(t,X)y.
\end{equation}
Inserting~\eqref{eq:strain} into the time derivative of the last relation gives
\begin{equation}\label{eq:Pinney}
 y_{tt}=\frac{\omega_0(\alpha)^2}{4y^3}+\tfrac12P[u](t,X)y\ge0 .
\end{equation}
The transformed Jacobian and its convexity also occur for the generalized equation~\cite[\S\S4.4--4.5]{HouQinSong2026}. We recall the two consequences for zeros used in the first paper~\cite[Lemmas~3.1--3.2]{Sun2026I}. Neither requires a condition on the slope at a zero.

\begin{lemma}\label{lem:safe}
If $\omega_0(\alpha)=0$ and $H\omega_0(\alpha)\le0$, then $q(t,X(t,\alpha))\le0$ for $0\le t<T_*$.
\end{lemma}

\begin{proof}
The initial derivative $y_t(0,\alpha)=-H\omega_0(\alpha)/2$ is nonnegative. By~\eqref{eq:Pinney} it stays nonnegative, and $q(t,X)=-2y_t/y$.
\end{proof}

\begin{lemma}\label{lem:breakdown}
If a nontrivial smooth mean-zero solution has $T_*<\infty$, there is a fixed zero $\alpha_*$ of $\omega_0$ such that
\begin{equation}\label{eq:dangerlower}
 q(t,X(t,\alpha_*))\ge\frac{2}{T_*-t}\qquad(0\le t<T_*).
\end{equation}
\end{lemma}

\begin{proof}
Put $q_0=H\omega_0$. At any label with $\omega_0(\alpha)\ne0$, convexity of $y$ implies that $y$ can decrease only on an initial interval. There
\[
 \partial_t\!\left(y_t^2+\frac{\omega_0(\alpha)^2}{4y^2}\right)
 =P[u](t,X)y y_t\le0.
\]
It follows that $y^2\ge\omega_0(\alpha)^2/(q_0(\alpha)^2+\omega_0(\alpha)^2)$ throughout the lifespan. This also holds if $y$ never decreases, since $y(0,\alpha)=1$.

By the continuation criterion there are times $t_n\uparrow T_*$ and labels $\alpha_n$ with $|\omega(t_n,X(t_n,\alpha_n))|\to\infty$. Hence $y(t_n,\alpha_n)\to0$ by~\eqref{eq:transportflow}. After taking a subsequence, $\alpha_n\to\alpha_*$, and the preceding lower bound forces $\omega_0(\alpha_*)=0$. For fixed $t<T_*$ the chord inequality for $y(\cdot,\alpha_n)$ between $0$ and $t_n$ gives, in the limit, $y(t,\alpha_*)\le1-t/T_*$. Thus $y(s,\alpha_*)\to0$ as $s\uparrow T_*$. Applying the tangent inequality at $t$ and letting $s\uparrow T_*$ yields $y_t(t,\alpha_*)\le-y(t,\alpha_*)/(T_*-t)$, which gives~\eqref{eq:dangerlower}.
\end{proof}

\begin{lemma}[Minimum and conserved slope]\label{lem:minimum}
Assume~\eqref{eq:mainhyp} and let $a(t)=X(t,a_0)$. Then $a(t)$ is the unique global minimum of $f(t,\cdot)$ and $q_a(t):=q(t,a(t))>0$. Moreover,
\begin{equation*}
 -\partial_x\omega(t,a(t))=-\omega_0'(a_0)=:\gamma\ge0
 \qquad(0\le t<T_*).
\end{equation*}
\end{lemma}

\begin{proof}
Since $\omega_0\not\equiv0$, the transport law gives a nonconstant primitive at every smooth time. At a global minimum $z$ of $f$, $\omega(t,z)=-f_x(t,z)=0$ and
\begin{equation}\label{eq:strictmin}
 q(t,z)=-\Lambda f(t,z)
 =\frac1{4\pi}\int_\T\frac{f(t,y)-f(t,z)}{\sin^2((z-y)/2)}\,dy>0 .
\end{equation}
Every zero is transported from an initial zero. By Lemma~\ref{lem:safe}, a minimum must therefore lie on the characteristic from $a_0$. At this minimum $-\omega_x=f_{xx}\ge0$. Differentiating~\eqref{eq:DG} in space gives $(\partial_t+u\partial_x)\omega_x=u_{xx}\omega$. The right-hand side vanishes along $a(t)$, so the vorticity slope there is constant.
\end{proof}

In coordinates centered at $a(t)$ set
\begin{equation}\label{eq:moving}
 w(t,x)=\omega(t,a(t)+x),\quad Q_w=Hw,\quad
 U(t,x)=u(t,a(t)+x)-u(t,a(t)).
\end{equation}
Then
\begin{equation}\label{eq:movingPDE}
 \partial_tw+U\partial_xw=Q_ww,\qquad U_x=Q_w,\qquad U(t,0)=0 .
\end{equation}
The relative primitive
\begin{equation}\label{eq:Omega}
 \Omega(t,x)=-\int_0^x w(t,y)\,dy=f(t,a(t)+x)-f(t,a(t))
\end{equation}
is periodic, takes values in $[0,\B(t)]$, and satisfies $\Omega(t,x)=\gamma x^2/2+O(|x|^3)$ locally uniformly in time. For $r\ge0$ set $x(r)=2\arccot r$, with $x(0)=\pi$, and define
\begin{align}
 A_+(r)&=\Omega(t,x(r)),&
 A_-(r)&=\Omega(t,-x(r)),\label{eq:tails}\\
 \rho(r)=-A_+'(r)&=-\frac{2w(t,x(r))}{1+r^2},&
 \ell(r)=-A_-'(r)&=\frac{2w(t,-x(r))}{1+r^2}.\label{eq:densities}
\end{align}
The densities can change sign. Both tails are nonnegative and satisfy
\begin{equation}\label{eq:tailbounds}
 A_+(0)=A_-(0)=\Omega(t,\pi),\qquad
 A_\pm(r)=\frac{2\gamma}{r^2}+O(r^{-3})\quad(r\to\infty),
\end{equation}
because $x(r)=2/r+O(r^{-3})$. Smoothness also gives $A_\pm^{(k)}(r)=O(r^{-2-k})$ for $k=1,2$. The equality at $r=0$ expresses continuity through the antipode and will cancel the boundary terms in Section~\ref{sec:subcritical}.

Integrating~\eqref{eq:Qbeta-intro} by parts on the two semicircles gives the first identity below. The endpoint term at the origin is $O(|x|^{2-\beta})$ and the weight vanishes at the antipode. The same change of variables in~\eqref{eq:strictmin} gives the strain. Thus
\begin{equation}\label{eq:tailmoments}
 \Q_\beta=\beta\int_0^\infty r^{\beta-1}(A_++A_-)\,dr,\qquad
 q_a=\frac1{2\pi}\int_0^\infty(A_++A_-)\,dr.
\end{equation}
Both integrals are strictly positive. For $\gamma>0$ the first ceases to converge at $\beta=2$.

\section{Damping of the primitive oscillation}\label{sec:amplitude}

In the evolution of $\B$, the flux at a maximum of $f=Hu$ and the flux at its minimum $a(t)$ enter with opposite signs. We estimate the first contribution from below in terms of $\B$ and the second from above in terms of $q_a$.

\begin{lemma}[Tail interpolation]\label{lem:interpolation}
Under~\eqref{eq:mainhyp}, for $1<\beta<2$ and $0\le t<T_*$,
\begin{equation}\label{eq:interpolation}
 q_a(t)^\beta\le\frac{(2\B(t))^{\beta-1}\Q_\beta(t)}{(2\pi)^\beta}.
\end{equation}
\end{lemma}

\begin{proof}
Set $h=A_++A_-$ and $G(r)=\int_0^r h(s)\,ds$. By~\eqref{eq:tailmoments},
$G(\infty)=2\pi q_a$ and $\beta\int_0^\infty r^{\beta-1}h(r)\,dr=\Q_\beta$.
Since $0\le h\le2\B$, we have $G(r)\le2\B r$. Thus
\[
 (2\pi q_a)^\beta
 =\beta\int_0^\infty G(r)^{\beta-1}h(r)\,dr
 \le (2\B)^{\beta-1}\Q_\beta .
\]
The constant is sharp even for smooth profiles with just two zeros. Take the even relative primitive whose two tails are $A_\pm(r)=(1+r^{2n})^{-1}$, $n\ge2$. On the circle the primitive equals $\sin^{2n}(x/2)/(\sin^{2n}(x/2)+\cos^{2n}(x/2))$, with its only extrema at $0$ and $\pi$. Its oscillation is one. The tails tend to the indicator of $[0,1)$ almost everywhere and are bounded by $\min(1,r^{-4})$. The two moment integrals in~\eqref{eq:tailmoments} therefore tend to the values for $h=2\mathbf 1_{[0,1)}$, which gives equality.
\end{proof}

\begin{lemma}[Flux at the extrema]\label{lem:potential-amplitude}
Under~\eqref{eq:mainhyp}, let $z$ be any global maximum of $f(t,\cdot)$ at a regular time $t$. Then
\begin{equation}\label{eq:quantpotential}
 \Pot(t,a(t))\le 4q_a(t)^2,\qquad
 \Pot(t,z)\ge\tfrac16\bigl(\B(t)-2q_a(t)\bigr)_+^2,
\end{equation}
where $s_+=\max\{s,0\}$.
\end{lemma}

\begin{proof}
For the kernel $K$ in~\eqref{eq:K}, we use the bounds
\begin{equation}\label{eq:kernel-weighted-upper}
 K(d)\ge\tfrac1{12}\quad (|d|<\pi),\qquad
 K\!\left(\tfrac{x-y}{2}\right)\sin^2\!\tfrac x2\sin^2\!\tfrac y2
 \le\tfrac12 \quad (0<x,y<2\pi).
\end{equation}
To prove the lower bound, set $g(d)=\sin d-d\cos d-\frac13\sin^3d$.
On $[0,\pi)$, $g(0)=0$ and $g'(d)=\sin d\,(d-\frac12\sin 2d)\ge0$. The bound follows from the evenness of $K$.
For the upper bound, put $d=|x-y|/2$. The product-to-sum identity gives
$0<\sin(x/2)\sin(y/2)\le(1+\cos d)/2=\cos^2(d/2)$.
If $0<d\le\pi/2$, then $\sin d-d\cos d=\int_0^d s\sin s\,ds\le d^3/3$ and $\sin d\ge2d/\pi$, so $K(d)\le\pi^3/96<1/2$. This bound extends to $d=0$ by continuity. If $\pi/2\le d<\pi$, write $\theta=\pi-d$. Using $\sin d-d\cos d\le\pi$ gives
\[
 K(d)\cos^4(d/2)\le
 \frac{\pi\sin(\theta/2)}{32\cos^3(\theta/2)}
 \le\frac{\pi}{16}<\frac12 .
\]

At $a(t)$ the function $h(x)=f(t,a(t)+x)-f(t,a(t))=\Omega(t,x)$ is nonnegative. The upper bound in~\eqref{eq:kernel-weighted-upper}, inserted in~\eqref{eq:positivekernel}, yields
\[
 \Pot(t,a(t))\le\frac1{4\pi^2}
 \left(\int_0^{2\pi}\Omega(t,x)\csc^2(x/2)\,dx\right)^2=4q_a(t)^2
\]
by~\eqref{eq:strictmin}. At $z$ let $k_z(x)=-h_z(x)=f(t,z)-f(t,z+x)\ge0$. Translation invariance and~\eqref{eq:strictmin} give
\[
 \int_0^{2\pi}k_z(x)\,dx=2\pi\B(t)-\int_0^{2\pi}\Omega(t,x)\,dx
 \ge 2\pi\bigl(\B(t)-2q_a(t)\bigr)_+ ,
\]
since $\int\Omega\,dx\le \int\Omega\csc^2(x/2)\,dx=4\pi q_a(t)$.
The lower bound $K\ge1/12$ in~\eqref{eq:positivekernel} gives
$\Pot(t,z)\ge(24\pi^2)^{-1}(\int_0^{2\pi}k_z\,dx)^2$.
\end{proof}

\begin{proposition}[Oscillation damping]\label{prop:amplitude}
There are absolute constants $c_0,C_0>0$ such that, under~\eqref{eq:mainhyp},
\begin{equation}\label{eq:Bdamping}
 D^+\B(t)\le -c_0\B(t)^2+C_0\Q_\beta(t)^2,\qquad
 0\le t<T_*,\quad \tfrac32\le\beta<2 .
\end{equation}
Here $D^+$ denotes the upper right Dini derivative. One may take $c_0=1/12$.
\end{proposition}

\begin{proof}
Since $\Omega_x=-w$, $U_x=Q_w$ and $\partial_x\Pot=\omega q$, equation~\eqref{eq:movingPDE} implies
$\partial_x(\partial_t\Omega+U\partial_x\Omega)=-2Q_ww$.
Integrating from $0$, where $U(t,0)=\Omega(t,0)=0$, gives
\begin{equation}\label{eq:primitivePDE}
 \partial_t\Omega(t,x)+U(t,x)\partial_x\Omega(t,x)
 =2\bigl(\Pot(t,a(t))-\Pot(t,a(t)+x)\bigr).
\end{equation}
The maximum $\B(t)=\max_x\Omega(t,x)$ is locally Lipschitz, and its upper right derivative is bounded by the largest $\partial_t\Omega(t,x)$ among its maximizers. Indeed, any limit of maximizers at times $t+h$ as $h\downarrow0$ is a maximizer at $t$, by compactness and continuity. At each such point $\partial_x\Omega=0$. Equations~\eqref{eq:primitivePDE} and~\eqref{eq:quantpotential} give
\begin{equation}\label{eq:Bq-damping}
 D^+\B\le8q_a^2-\tfrac13(\B-2q_a)_+^2
 \le\tfrac{28}{3}q_a^2-\tfrac16\B^2,
\end{equation}
where $(B-c)_+^2\ge B^2/2-c^2$ for $B,c\ge0$.

By~\eqref{eq:interpolation}, $4\pi^2 q_a^2\le (2\B)^{2-2/\beta}\Q_\beta^{2/\beta}$. For $0<\eta<1$, Young's inequality with conjugate exponents $\beta/(\beta-1)\in(2,3]$ and $\beta\in[3/2,2)$ yields
\[
 (2\B)^{2-2/\beta}\Q_\beta^{2/\beta}\le
 4\eta^2\B^2+\eta^{-2}\Q_\beta^2 .
\]
Taking $\eta=1/4$ in~\eqref{eq:Bq-damping} leaves a coefficient at most $-1/12$ on $\B^2$ and proves~\eqref{eq:Bdamping}.
\end{proof}

\section{Subcritical moments}\label{sec:subcritical}

Fix a smooth real-valued profile $w$ of mean zero on $\T$ such that
\[
 w(0)=0,\qquad \Omega(x):=-\int_0^x w(y)\,dy\ge0\quad\text{for all }x\in\T.
\]
Let $Q_w=Hw$, let $U'=Q_w$ with $U(0)=0$, and write $\B=\max_{\T}\Omega$. The two tails are
\[
 a(r):=\Omega(2\arccot r),\qquad
 b(r):=\Omega(-2\arccot r)\qquad(r\ge0).
\]
They satisfy $0\le a,b\le\B$ and $a(0)=b(0)=\Omega(\pi)=:\mu$. At the minimum $x=0$, put $\gamma=-w'(0)=\Omega''(0)\ge0$. Taylor expansion gives
\begin{equation}\label{eq:section5-decay}
 c(r)=2\gamma r^{-2}+O(r^{-3}),\qquad
 c^{(k)}(r)=O(r^{-2-k})\quad(k=0,1,2;\ c=a,b)
\end{equation}
as $r\to\infty$. The moment
\begin{equation}\label{eq:subcritical-Q}
 \Q_\beta
 =-\int_{-\pi}^{\pi}\sgn(x)\,w(x)\,\Bigl|\cot\frac{x}{2}\Bigr|^\beta dx
 =\beta\int_0^\infty r^{\beta-1}\bigl(a(r)+b(r)\bigr)\,dr
\end{equation}
is finite for $1<\beta<2$. Its derivative along the vector field~\eqref{eq:movingPDE} is
\begin{equation}\label{eq:subcritical-vectorfield}
 \mathcal{F}_\beta(w)
 :=-\int_{-\pi}^{\pi}\sgn(x)
       \bigl(Q_w(x)w(x)-U(x)w'(x)\bigr)\,\Bigl|\cot\frac{x}{2}\Bigr|^\beta dx.
\end{equation}
Since $w(0)=U(0)=0$, the integrand is $O(|x|^{1-\beta})$ near zero. We first express $\mathcal F_\beta$ through $a,b$ for compact tails, and then extend the identity to~\eqref{eq:section5-decay}.

\subsection{The half-line finite part}\label{subsec:fp}

Two self-interaction terms have a second-order pole at $r=s$. Their finite parts become nonpositive quadratic forms in logarithmic coordinates. The calculation below extends the identity of~\cite[Lemma~A.1]{Sun2026I} to subcritical weights and to the decay in~\eqref{eq:section5-decay}.

\begin{lemma}[Subcritical half-line finite-part identity]\label{lem:subcritical-fp}
Let $a\in C^2([0,\infty))$ be real-valued with $a^{(k)}(r)=O(r^{-2-k})$ as $r\to\infty$ for $k=0,1,2$. For any $0<j<3$, set
\[
 m_j(r,s)=\frac{(rs)^{(j-1)/2}(r+s)}2,\qquad
 F_j(\tau)=e^{j\tau/2}a(e^\tau)\quad(\tau\in\R),\qquad
 L(v)=\frac{\cosh(v/2)}{4\sinh^2(v/2)}.
\]
Then $F_j\in H^1(\R)$, and the finite-part limit exists and satisfies
\begin{equation}\label{eq:subcritical-fp}
\begin{split}
 E_j[a]
 &:=
 \lim_{\varepsilon\downarrow0}
 \left[
 \iint_{\substack{r,s>0\\|r-s|>\varepsilon}}
       \frac{m_j(r,s)\,a(r)a(s)}{(r-s)^2}\,dr\,ds
 -\frac2\varepsilon\int_0^\infty r^ja(r)^2\,dr
 \right]\\
 &=-\frac12\iint_{\R^2}\bigl(F_j(\tau)-F_j(\sigma)\bigr)^2L(\tau-\sigma)\,d\tau\,d\sigma\le0.
\end{split}
\end{equation}
\end{lemma}

\begin{proof}
Write $G(r)=r^{j/2}a(r)$. Both $F_j$ and $F_j'$ are $O(e^{j\tau/2})$ as $\tau\to-\infty$ and $O(e^{(j/2-2)\tau})$ as $\tau\to\infty$. Thus $F_j\in H^1(\R)$. Off the diagonal the integrand before truncation is
\[
 G(r)G(s)L(\log(r/s))\,\frac{dr\,ds}{rs}.
\]
For $z=s/r$ and $\delta=\varepsilon/r$, the primitive of $(1+z)/(2\sqrt z(1-z)^2)$ is $\sqrt z/(1-z)$. Hence the row integral equals
\[
 R_\varepsilon(r):=\int_{\substack{s>0\\|r-s|>\varepsilon}}
 L\!\left(\log\frac{r}{s}\right)\frac{ds}{s}
 =
 \begin{cases}
 (\sqrt{1-\delta}+\sqrt{1+\delta})/\delta,&0<\delta<1,\\
 \sqrt{1+\delta}/\delta,&\delta\ge1.
 \end{cases}
\]
For $r>\varepsilon$ the difference $|R_\varepsilon(r)-2r/\varepsilon|$ is bounded by $C\varepsilon/r$. For $r\le\varepsilon$ it is bounded by $C(r/\varepsilon)^{1/2}$. Since $j<3$, $\int_0^\infty r^ja(r)^2\,dr<\infty$. These row estimates and $2|G(r)G(s)|\le G(r)^2+G(s)^2$ give absolute convergence off the excluded strip. Subtracting $(G(r)-G(s))^2$ from $G(r)^2+G(s)^2$ in the symmetrized integral leaves the row error
$\int_0^\infty G(r)^2(R_\varepsilon(r)-2r/\varepsilon)\,dr/r$.
Its absolute value is at most
\[
 C\varepsilon\int_\varepsilon^\infty r^{j-2}a(r)^2\,dr
 +C\varepsilon^{-1/2}\int_0^\varepsilon r^{j-1/2}a(r)^2\,dr,
\]
which tends to zero. The orders for $0<j<1$, $j=1$, and $j>1$ are respectively $O(\varepsilon^j)$, $O(\varepsilon|\log\varepsilon|)$, and $O(\varepsilon)$. Monotone convergence for the difference square gives~\eqref{eq:subcritical-fp} after setting $(r,s)=(e^\tau,e^\sigma)$. To see finiteness, use $L(v)=v^{-2}+O(1)$ at zero, exponential decay at infinity, and
\[
 \|F_j(\cdot+v)-F_j\|_2^2
 \le \min\{v^2\|F_j'\|_2^2,4\|F_j\|_2^2\}.
\]
\end{proof}

\subsection{The identity for compact tails}\label{subsec:compact}

Suppose first that the tails of the smooth profile $w$ have compact support, so $w=0$ near the origin. Put $\rho=-a'$ and $\ell=-b'$. Under $X=\cot(x/2)$, the signed measure $w(x)\,dx$ has density $\sigma(X)=-\rho(X)$ for $X>0$ and $\sigma(X)=\ell(-X)$ for $X<0$. Its total mass is zero since $\int_0^\infty\rho=\int_0^\infty\ell=\mu$. For the signed coordinate $X$ write $\xi(X)=2\arctan(1/X)$ modulo $2\pi$, with $\xi(0)=\pi$. Then
\begin{equation}\label{eq:cayley}
\begin{split}
 \widetilde Q(X):=Q_w(\xi(X))&=\frac1{2\pi}\pv\int_{\R}
       \sigma(Y)\frac{XY+1}{Y-X}\,dY,\\
 \widetilde U(X):=U(\xi(X))&=\frac1\pi\int_{\R}\sigma(Y)\log|X-Y|\,dY.
\end{split}
\end{equation}
Indeed, the Hilbert kernel becomes $(XY+1)/(Y-X)$. Integrating it in $x$ from $0$ to $\xi(X)$ gives the logarithm of the chord ratio
\[
 \frac{|\sin((\xi(X)-\xi(Y))/2)|}{|\sin(\xi(Y)/2)|}
   =\frac{|X-Y|}{\sqrt{1+X^2}}
\]
with prefactor $1/\pi$. The $Y$-independent term integrates to zero.

For $r,s>0$, write $d=r-s$ and $h=r+s$, and define the symmetric kernels
\begin{align*}
 \mathcal{A}_{\beta,1}(r,s)
 &=\frac12\frac{r^\beta-s^\beta}{d}
   +\frac{\beta}{4}(r^{\beta-1}+s^{\beta-1})\log|d|,\\
 \mathcal{A}_{\beta,3}(r,s)
 &=\frac{rs}{2}\frac{r^\beta-s^\beta}{d}
   +\frac{\beta}{4}(r^{\beta+1}+s^{\beta+1})\log|d|,\\
 \mathcal{C}_{\beta,1}(r,s)
 &=-\frac12\frac{r^\beta+s^\beta}{h}
   -\frac{\beta}{4}(r^{\beta-1}+s^{\beta-1})\log h,\\
 \mathcal{C}_{\beta,3}(r,s)
 &=\frac{rs}{2}\frac{r^\beta+s^\beta}{h}
   -\frac{\beta}{4}(r^{\beta+1}+s^{\beta+1})\log h.
\end{align*}
The quotient $(r^\beta-s^\beta)/(r-s)$ extends smoothly across the interior diagonal, as seen by integrating $\beta((1-\theta)s+\theta r)^{\beta-1}$ over $0\le\theta\le1$. Set $\mathcal A_\beta=\mathcal A_{\beta,1}+\mathcal A_{\beta,3}$ and $\mathcal C_\beta=\mathcal C_{\beta,1}+\mathcal C_{\beta,3}$. For $k=1,3$ let $S_{\beta,k}=\partial_r\partial_s\mathcal A_{\beta,k}$ and $T_{\beta,k}=\partial_r\partial_s\mathcal C_{\beta,k}$ away from the diagonal. Differentiation gives
\begin{align}
 S_{\beta,1}(r,s)
 ={}&\frac{3\beta}{4}
       \frac{r^{\beta-1}+s^{\beta-1}}{d^2}
     -\frac{r^\beta-s^\beta}{d^3}
     +\frac{\beta(\beta-1)}4
       \frac{s^{\beta-2}-r^{\beta-2}}d,
       \label{eq:subcritical-S1}\\
 S_{\beta,3}(r,s)
 ={}&-\frac{\beta(\beta-1)}4
       \frac{r^\beta-s^\beta}d
     +\frac{\beta}{4}
       \frac{2rs(r^{\beta-1}+s^{\beta-1})
                      +r^{\beta+1}+s^{\beta+1}}{d^2}
     -rs\frac{r^\beta-s^\beta}{d^3},
       \label{eq:subcritical-S3}\\
 T_{\beta,1}(r,s)
 ={}&\frac{3\beta}{4}
       \frac{r^{\beta-1}+s^{\beta-1}}{h^2}
     -\frac{r^\beta+s^\beta}{h^3}
     -\frac{\beta(\beta-1)}4
       \frac{r^{\beta-2}+s^{\beta-2}}h,
       \label{eq:subcritical-T1}\\
 T_{\beta,3}(r,s)
 ={}&-\frac{\beta(\beta-1)}4
       \frac{r^\beta+s^\beta}h
     -\frac{\beta rs}{2}
       \frac{r^{\beta-1}+s^{\beta-1}}{h^2}
     +rs\frac{r^\beta+s^\beta}{h^3}
     +\frac{\beta}{4}
       \frac{r^{\beta+1}+s^{\beta+1}}{h^2}.
       \label{eq:subcritical-T3}
\end{align}
The diagonal part of $S_{\beta,k}$ has the same pole as $(\beta/2)m_j(r,s)/d^2$, where $j=\beta-1$ for $k=1$ and $j=\beta+1$ for $k=3$. Define
\begin{equation}\label{eq:subcritical-R}
 R_{\beta,1}(r,s)
   :=S_{\beta,1}(r,s)-\frac{\beta}{2}\frac{m_{\beta-1}(r,s)}{d^2},
 \qquad
 R_{\beta,3}(r,s)
   :=S_{\beta,3}(r,s)-\frac{\beta}{2}\frac{m_{\beta+1}(r,s)}{d^2}.
\end{equation}
Each remainder extends smoothly across $r=s>0$. Indeed the divided differences in the nonlogarithmic terms are smooth there. In the logarithmic terms, $r^j+s^j-2m_j=O(d^2)$ and $s^{j-1}-r^{j-1}=O(d)$ locally along the diagonal.

\begin{lemma}[Exact split tail identity for compact tails]\label{lem:compact-split}
If the tails $a,b$ of $w$ are compactly supported, then for $1<\beta<2$,
\begin{equation}\label{eq:subcritical-tail-identity}
\begin{split}
 \pi\mathcal{F}_\beta(w)
 ={}&\frac{\beta}{2}
       \sum_{j\in\{\beta-1,\beta+1\}}
                 \bigl(E_j[a]+E_j[b]\bigr)\\
 &+\sum_{k\in\{1,3\}}\iint_{(0,\infty)^2}
       \bigl(a(r)a(s)+b(r)b(s)\bigr)R_{\beta,k}(r,s)\,dr\,ds\\
 &+2\sum_{k\in\{1,3\}}\iint_{(0,\infty)^2}
       a(r)b(s)T_{\beta,k}(r,s)\,dr\,ds,
\end{split}
\end{equation}
where all integrals on the second and third lines are absolutely convergent.
\end{lemma}

\begin{proof}
Since $w$ vanishes near $x=0$, integrating the $Uw'$ term in~\eqref{eq:subcritical-vectorfield} by parts on $(-\pi,0)$ and $(0,\pi)$ gives
\[
 \mathcal{F}_\beta(w)=-\int_{-\pi}^{\pi}\sgn(x)\,w(x)
 \left[2Q_w(x)\,\Bigl|\cot\frac{x}{2}\Bigr|^\beta
       +U(x)\frac{d}{dx}\Bigl(\Bigl|\cot\frac{x}{2}\Bigr|^\beta\Bigr)\right]dx.
\]
For $x>0$, setting $r=\cot(x/2)$ gives $(r^\beta)_x=-(\beta/2)p_\beta(r)$, where $p_\beta(r)=r^{\beta-1}+r^{\beta+1}$. The sign reverses on $x<0$ for $r=\cot(|x|/2)$. Substitution of~\eqref{eq:cayley} gives the unsymmetrized self-interaction kernel
\[
 r^\beta\frac{1+rs}{r-s}+\frac{\beta}{2}p_\beta(r)\log|r-s|.
\]
A symmetric principal-value truncation and the exchange $r\leftrightarrow s$ give $\mathcal A_\beta$. The two opposite-side contributions to the kernel multiplying $\rho(r)\ell(s)$ sum to
\[
 \frac{(rs-1)(r^\beta+s^\beta)}{r+s}
 -\frac{\beta}{2}\bigl(p_\beta(r)+p_\beta(s)\bigr)\log(r+s)
 =2\mathcal C_\beta(r,s).
\]
The resulting integrals converge absolutely, and
\begin{equation}\label{eq:subcritical-density-identity}
 \pi\mathcal{F}_\beta(w)=
 \iint_{(0,\infty)^2}
 \Bigl[\bigl(\rho(r)\rho(s)+\ell(r)\ell(s)\bigr)\mathcal{A}_\beta(r,s)
       +2\rho(r)\ell(s)\mathcal{C}_\beta(r,s)\Bigr]\,dr\,ds.
\end{equation}

Replace both logarithms by $\lambda_\eta(z)=\frac12\log(z^2+\eta^2)$, at $z=d$ and $z=h$, respectively. Denote the modified kernels by $\mathcal A_{\beta,k,\eta}$ and $\mathcal C_{\beta,k,\eta}$. They converge in the density integrals by local integrability of the logarithms. For fixed $\eta>0$ the kernels are continuous up to the axes and satisfy
\[
 \mathcal{A}_{\beta,k,\eta}(0,s)+\mathcal{C}_{\beta,k,\eta}(0,s)=0\quad(s\ge0),
 \qquad \mathcal{A}_{\beta,k,\eta}(0,0)=\mathcal{C}_{\beta,k,\eta}(0,0)=0.
\]
Fix $M$ larger than both support radii. On $(0,M)^2$ the mixed derivatives of the nonlogarithmic terms are bounded by $C_M(h^{\beta-3}+h^{\beta-1})$. To verify the angular bound, take $r\ge s$, divide out the indicated power of $r$, and put $z=s/r$. The divided differences are smooth at $z=1$, and differentiation in $s$ uses at most one derivative of $s^\beta$ at $z=0$. The mixed derivatives of the regularized logarithmic terms are bounded by $C_{M,\eta}(1+r^{\beta-2}+s^{\beta-2})$, since $\lambda_\eta'$ and $\lambda_\eta''$ are bounded. Both majorants are integrable for $\beta>1$. Integration by parts first on $(h_0,M)^2$ and then letting $h_0\downarrow0$ gives the boundary contribution
\[
 2\mu^2\bigl(\mathcal{A}_{\beta,k,\eta}(0,0)+\mathcal{C}_{\beta,k,\eta}(0,0)\bigr)
 +2\mu\int_0^\infty\bigl(a(s)+b(s)\bigr)\,\partial_s\bigl(\mathcal{A}_{\beta,k,\eta}(0,s)+\mathcal{C}_{\beta,k,\eta}(0,s)\bigr)\,ds=0
\]
for each $k=1,3$. Here the tangential derivatives on $r=h_0$ are bounded by $C_{M,\eta}(1+s^{\beta-2})$, uniformly as $h_0\downarrow0$. The corresponding estimates hold on $s=h_0$ by symmetry. Thus the boundary terms cancel for each $\eta>0$.

For the cross terms, $|\lambda_\eta'(h)|\le h^{-1}$ and $|\lambda_\eta''(h)|\le h^{-2}$. Uniformly in $\eta$, the mixed derivatives are bounded in absolute value by
\[
 \begin{aligned}
 C\bigl(h^{\beta-3}+(r^{\beta-2}+s^{\beta-2})h^{-1}\bigr)
       &\quad(k=1),\\
 Ch^{\beta-1}&\quad(k=3).
 \end{aligned}
\]
Both bounds are integrable on $(0,M)^2$. For the angular singularity in the first bound, set $r=ht$ and $s=h(1-t)$. The angular integral of $t^{\beta-2}+(1-t)^{\beta-2}$ is finite. Dominated convergence gives the third line of~\eqref{eq:subcritical-tail-identity}.

For the logarithmic self-interactions put $K_\eta(d)=(d^2-\eta^2)/(d^2+\eta^2)^2$. Factoring $r^j+s^j-2m_j(r,s)$ gives
\begin{align*}
 \frac{\beta}{4}\partial_r\partial_s\bigl[(r^j+s^j)\lambda_\eta(d)\bigr]
 ={}&\frac{\beta}{2}m_j(r,s)K_\eta(d)
    +\frac{\beta}{4}\bigl(r^{(j+1)/2}-s^{(j+1)/2}\bigr)\bigl(r^{(j-1)/2}-s^{(j-1)/2}\bigr)K_\eta(d)\\
    &+\frac{\beta j}{4}(s^{j-1}-r^{j-1})\frac{d}{d^2+\eta^2}.
\end{align*}
The last two terms converge in $L^1((0,M)^2)$. Indeed $|K_\eta(d)|\le d^{-2}$ and $|d|/(d^2+\eta^2)\le |d|^{-1}$. The resulting bounds are homogeneous of degree $j-2$, bounded near the interior diagonal, and have at most integrable angular powers $z^{(j-1)/2}$ or $z^{j-1}$ near $z=\min(r,s)/\max(r,s)=0$. Since $j>0$, radial integration near the corner is finite as well. Together with the nonlogarithmic terms these limits give $R_{\beta,k}$.

For the first term put $d=r-s$, $x=(r+s)/2$ and integrate first in $x$. The substitution $y=x^2-d^2/4$ gives $m_j\,dx=\frac12 y^{(j-1)/2}\,dy$. Thus its coefficient as a function of $d$ is
\[
 g_j(d)=\tfrac12\int_0^\infty a(t+d/2)a(t-d/2)y^{(j-1)/2}\,dy,
 \qquad t=\sqrt{y+d^2/4}.
\]
For $|d|\le1$, Taylor expansion at $\sqrt y$ cancels the terms linear in $\pm d/2$, and $0\le t-\sqrt y\le\min(|d|/2,d^2/(8\sqrt y))$. The absolute difference of the weighted integrands at $d$ and $0$ is at most
$C d^2(1+y^{-1/2})y^{(j-1)/2}\mathbf 1_{[0,M^2]}(y)$.
This is integrable for $j>0$, giving $g_j(d)-g_j(0)=O(d^2)$. Since $K_\eta(d)=-\partial_d(d/(d^2+\eta^2))$, it has zero integral on $\R$. Subtract $g_j(0)=\int_0^\infty r^ja(r)^2\,dr$ before passing to the limit to obtain
\[
 \lim_{\eta\downarrow0}\iint_{(0,\infty)^2}a(r)a(s)m_j(r,s)K_\eta(r-s)\,dr\,ds
 =\int_{\R}\frac{g_j(d)-g_j(0)}{d^2}\,dd
 =E_j[a],
\]
where the last equality follows by integrating $d^{-2}$ over $|d|>\varepsilon$. The same argument with $b$ completes the identity.
\end{proof}

\subsection{Kernel estimates near the critical exponent}\label{subsec:perturbation}

At the critical exponent $\beta=2$, both self-remainders $R_{2,1}$ and $R_{2,3}$ vanish identically, while the cross-kernels reduce to the nonpositive rational kernels
\[
 T_{2,1}(r,s)=-\frac{(r-s)^2}{2(r+s)^3}\le0,\qquad
 T_{2,3}(r,s)=-\frac{rs(r^2+6rs+s^2)}{2(r+s)^3}\le0.
\]
To compare kernels of the same degree, set
\[
 \widetilde T_{\beta,1}(r,s):=(rs)^{(\beta-2)/2}T_{2,1}(r,s)\le0,\qquad
 \widetilde T_{\beta,3}(r,s):=(rs)^{(\beta-2)/2}T_{2,3}(r,s)\le0.
\]
Their degrees are $\beta-3$ and $\beta-1$, respectively.

\begin{lemma}[Uniform $O(2-\beta)$ kernel bounds]\label{lem:perturbation}
Let $k_{\beta,1}(v)=R_{\beta,1}(e^{v/2},e^{-v/2})$ and
$\widetilde k_{\beta,1}(v)=(T_{\beta,1}-\widetilde T_{\beta,1})(e^{v/2},e^{-v/2})$. For an absolute constant $C$ and $3/2\le\beta<2$,
\begin{align}
 \|k_{\beta,1}\|_{L^1(\R)}+\|\widetilde k_{\beta,1}\|_{L^1(\R)}
 &\le C(2-\beta),\label{eq:subcritical-lowbounds}\\
 |R_{\beta,3}(r,s)|+|T_{\beta,3}(r,s)-\widetilde T_{\beta,3}(r,s)|
 &\le C(2-\beta)(r^{\beta-1}+s^{\beta-1})\quad(r,s>0).\label{eq:subcritical-highbounds}
\end{align}
Consequently, if the tails of $w$ have compact support, then, with $F_{j,c}(\tau)=e^{j\tau/2}c(e^\tau)$ for $c=a,b$,
\begin{equation}\label{eq:subcritical-dissipative-estimate}
\begin{split}
 \mathcal{F}_\beta(w)
 \le{}&-\frac{\beta}{4\pi}
 \sum_{\substack{j\in\{\beta-1,\beta+1\}\\c\in\{a,b\}}}
 \iint_{\R^2}\bigl(F_{j,c}(\tau)-F_{j,c}(\sigma)\bigr)^2L(\tau-\sigma)\,d\tau\,d\sigma\\
 &+C(2-\beta)\bigl(\B^2+\Q_\beta^2\bigr).
\end{split}
\end{equation}
\end{lemma}

\begin{proof}
Write $\nu=2-\beta\in(0,1/2]$. Evaluating~\eqref{eq:subcritical-S1} and~\eqref{eq:subcritical-R} at $(e^{v/2},e^{-v/2})$ gives
\[
 \begin{aligned}
 k_{\beta,1}(v)
 &=\frac{3\beta\cosh((\beta-1)v/2)-\beta\cosh(v/2)}{8\sinh^2(v/2)}
     -\frac{\sinh(\beta v/2)}{4\sinh^3(v/2)}\\
 &\quad+\frac{\beta(\beta-1)\sinh((2-\beta)v/2)}{4\sinh(v/2)}.
 \end{aligned}
\]
At $v=0$ the coefficient of $v^{-2}$ is $3\beta/2-\beta/2-\beta=0$. The power series are even in $v$ after division, with coefficients smooth in $\beta$. This gives uniform bounds for $k_{\beta,1}$ and $\partial_\beta k_{\beta,1}$ on $|v|\le1$. The cross difference is smooth there since its denominator uses $r+s$.

For $|v|\ge1$, the terms in~\eqref{eq:subcritical-S1} and~\eqref{eq:subcritical-T1} on $rs=1$ decay at least as $e^{-(\beta-1)|v|/2}$. For example, the term containing $s^{\beta-2}$ divided by $r+s$ has this decay for $v>0$. Differentiating in $\beta$ costs at most a factor $C(1+|v|)$. The critical comparison kernel is independent of $\beta$ on $rs=1$. Consequently
\[
 |\partial_\beta k_{\beta,1}(v)|+
 |\partial_\beta\widetilde k_{\beta,1}(v)|
 \le C(1+|v|)e^{-|v|/4}
 \qquad(|v|\ge1,\ 3/2\le\beta\le2).
\]
Both differences vanish at $\beta=2$. Integrating the derivative estimates in $\beta$ and $v$ proves~\eqref{eq:subcritical-lowbounds}.

By homogeneity and symmetry it suffices to prove~\eqref{eq:subcritical-highbounds} at $(1,z)$, $0<z\le1$. The pole cancellation following~\eqref{eq:subcritical-R} holds jointly smoothly in $(z,\beta)$ near $z=1$. Near $z=0$, use~\eqref{eq:subcritical-S3},~\eqref{eq:subcritical-T3} and
\[
 m_{\beta+1}(1,z)=\tfrac12 z^{\beta/2}(1+z),\qquad
 \widetilde T_{\beta,3}(1,z)
   =-\frac{z^{\beta/2}(1+6z+z^2)}{2(1+z)^3}.
\]
All powers depending on $\beta$ have exponent at least $\beta/2\ge3/4$. Their $\beta$-derivatives, of the form $p'(\beta)z^{p(\beta)}\log z$, tend uniformly to zero at that endpoint. The two differences both have value $\beta(2-\beta)/4$ at $z=0$. Their first $\beta$-derivatives are therefore bounded on the closed rectangle. The mean value theorem between $\beta$ and $2$, followed by rescaling, gives~\eqref{eq:subcritical-highbounds}.

We now bound the last two lines of~\eqref{eq:subcritical-tail-identity}. The integrals with $\widetilde T_{\beta,k}$ are nonpositive since $a,b\ge0$. For $r=e^\tau$, $s=e^\sigma$, homogeneity gives
\[
 R_{\beta,1}(r,s)\,dr\,ds
  =(rs)^{(\beta-1)/2}k_{\beta,1}(\tau-\sigma)\,d\tau\,d\sigma .
\]
The same change of variables applies to $T_{\beta,1}-\widetilde T_{\beta,1}$. Young's convolution inequality and~\eqref{eq:subcritical-lowbounds} bound their contribution by
\[
 C\nu\bigl(\|F_{\beta-1,a}\|_{L^2(\R)}^2+\|F_{\beta-1,b}\|_{L^2(\R)}^2\bigr)
 =C\nu\int_0^\infty r^{\beta-2}\bigl(a(r)^2+b(r)^2\bigr)\,dr.
\]
The absolute contribution of the two degree-$(\beta-1)$ remainders is at most
\[
 C\nu\left(\int_0^\infty r^{\beta-1}\bigl(a(r)+b(r)\bigr)\,dr\right)
     \left(\int_0^\infty\bigl(a(s)+b(s)\bigr)\,ds\right).
\]
Splitting each integral at one, using $a,b\le\B$ and~\eqref{eq:subcritical-Q}, gives
\[
 \begin{aligned}
 \int_0^\infty r^{\beta-2}(a^2+b^2)\,dr
 &\le \frac{2\B^2}{\beta-1}+\frac{\B\Q_\beta}{\beta},\\
 \int_0^\infty(a+b)\,dr&\le 2\B+\frac{\Q_\beta}{\beta}.
 \end{aligned}
\]
Since $\beta\ge3/2$, these estimates and Lemma~\ref{lem:subcritical-fp} yield~\eqref{eq:subcritical-dissipative-estimate}.
\end{proof}

\subsection{Removal of the tail cutoff}\label{subsec:approximation}

At a simple crossing, $\rho(r),\ell(r)=4\gamma r^{-3}+O(r^{-4})$ as $r\to\infty$. With the other variable in a bounded interval, the logarithmic terms in~\eqref{eq:subcritical-density-identity} include factors of order $r^{\beta-2}\log r$. The separate density integrals can therefore fail to converge absolutely. We take the limit after transferring the derivatives to the kernels.

\begin{lemma}[Approximation by compact tails]\label{lem:approximation}
For every profile $w$ satisfying the hypotheses of this section,~\eqref{eq:subcritical-tail-identity} holds for $1<\beta<2$, and~\eqref{eq:subcritical-dissipative-estimate} holds for $3/2\le\beta<2$ with the same absolute constant.
\end{lemma}

\begin{proof}
Choose $\chi\in C^\infty([0,\infty))$ with $0\le\chi\le1$, equal to one on $[0,1]$ and to zero on $[2,\infty)$. For $R\ge1$ put
\[
 \Omega_R(x):=\chi\!\left(\frac{|\cot(x/2)|}{R}\right)\Omega(x),\qquad
 w_R(x):=-\partial_x\Omega_R(x),
\]
and set $\Omega_R(0)=0$. The new tails are $a_R(r)=\chi(r/R)a(r)$ and $b_R(r)=\chi(r/R)b(r)$. The primitive $\Omega_R$ is identically zero near $x=0$ and agrees with $\Omega$ near $x=\pm\pi$. Thus $w_R$ is smooth and periodic with mean zero. Its tails agree at $r=0$ and lie between zero and $\B$.

The difference $w_R-w$ is supported on the closed arc $|x|\le2\arccot R$, of length $O(R^{-1})$. Only the derivatives of $\psi_R(x)=\chi(|\cot(x/2)|/R)$ are supported in the transition region $R\le|\cot(x/2)|\le2R$. There $|\psi_R'|\le CR$ and $|\psi_R''|\le CR^2$. Since $\Omega=O(x^2)$, $\Omega'=O(|x|)$ and $\Omega''=O(1)$, the product rule yields
\[
 \|w_R-w\|_\infty=O(R^{-1}),\qquad \sup_{R\ge1}\|w_R\|_{C^1}<\infty .
\]
In particular $|w_R(x)|\le C|x|$ for $-\pi\le x\le\pi$. Interpolation gives $w_R\to w$ in $C^\alpha(\T)$ for $0<\alpha<1$. Boundedness of the periodic Hilbert transform on $C^\alpha$ then gives $Q_{w,R}=Hw_R\to Q_w$ uniformly. Thus $U_R(x)=\int_0^x Q_{w,R}(y)\,dy$ tends uniformly to $U$, with $|U_R(x)|\le C|x|$. For each fixed $1<\beta<2$,
\[
 \bigl|Q_{w,R}(x)w_R(x)-U_R(x)w_R'(x)\bigr|\,\Bigl|\cot\frac{x}{2}\Bigr|^\beta
 \le C|x|^{1-\beta}\in L^1(-\pi,\pi)
\]
uniformly in $R$. On every compact subset away from the origin $w_R=w$ eventually, together with its derivative. Dominated convergence gives $\mathcal F_\beta(w_R)\to\mathcal F_\beta(w)$.

For $j=\beta-1,\beta+1$ and $c=a,b$, the functions $F_{j,c_R}(\tau)=\chi(e^\tau/R)F_{j,c}(\tau)$ converge in $H^1(\R)$ to $F_{j,c}$. Indeed the derivative of the cutoff in $\tau$ is bounded independently of $R$ and is supported in $\log R\le\tau\le\log(2R)$. The translation bound in Lemma~\ref{lem:subcritical-fp} now gives $E_j[c_R]\to E_j[c]$.

For each fixed $1<\beta<2$, the formulas in the proof of Lemma~\ref{lem:perturbation} give
\[
 \begin{aligned}
 |R_{\beta,1}(e^{v/2},e^{-v/2})|+|T_{\beta,1}(e^{v/2},e^{-v/2})|
   &\le C_\beta e^{-(\beta-1)|v|/2}\quad (|v|\ge1),\\
 |R_{\beta,3}(r,s)|+|T_{\beta,3}(r,s)|
   &\le C_\beta(r^{\beta-1}+s^{\beta-1}).
 \end{aligned}
\]
The low-degree kernels are bounded near $v=0$ by diagonal cancellation for $R_{\beta,1}$ and smoothness for $T_{\beta,1}$. For the second estimate, normalize to $(1,z)$ as above and use the positive exponents of all $\beta$-dependent powers of $z$. Thus the estimates apply throughout $1<\beta<2$, with constants allowed to depend on this fixed exponent. The degree-$(\beta-3)$ terms converge by $L^2$ continuity of convolution with the corresponding $L^1$ kernels. The degree-$(\beta-1)$ terms converge by dominated convergence, since $\int_0^\infty (1+r^{\beta-1})(a+b)\,dr<\infty$ and $0\le c_R\le c$. Passing to the limit in~\eqref{eq:subcritical-tail-identity} proves the identity. Finally $\Q_\beta(w_R)\to\Q_\beta(w)$ by~\eqref{eq:subcritical-Q}, and $\max\Omega_R\le\B$. Passing to the limit in~\eqref{eq:subcritical-dissipative-estimate} therefore preserves its uniform constant for $3/2\le\beta<2$.
\end{proof}

\subsection{The endpoint limit and the growth estimate}\label{subsec:endpoint}

By~\eqref{eq:section5-decay}, $a(r)+b(r)=4\gamma r^{-2}+O(r^{-3})$. In~\eqref{eq:subcritical-Q} the leading term on $[1,\infty)$ contributes $4\gamma\beta/(2-\beta)$. The remainder there and the integral over $[0,1]$ are bounded as $\beta\uparrow2$. Hence
\begin{equation}\label{eq:subcritical-endpoint-limit}
 \lim_{\beta\uparrow2}(2-\beta)\Q_\beta=8\gamma.
\end{equation}
Lemma~\ref{lem:minimum} identifies $\gamma$ with the conserved slope $-\omega_0'(a_0)$, so the limit has the same value at every fixed regular time.

\begin{proposition}[Uniform subcritical moment growth]\label{prop:subcritical}
There exists an absolute constant $C_1>0$ such that, for every smooth real-valued zero-mean profile $w\in C^\infty(\T)$ with $w(0)=0$ and $\Omega(x)=-\int_0^x w(y)\,dy\ge0$, and every $\beta\in[3/2,2)$,
\begin{equation}\label{eq:Qgrowth}
 \mathcal{F}_\beta(w)\le C_1(2-\beta)\bigl(\B^2+\Q_\beta^2\bigr).
\end{equation}
In particular, along the maximal smooth solution of~\eqref{eq:DG} under~\eqref{eq:mainhyp}, $\Q_\beta$ is continuously differentiable on $[0,T_*)$ and satisfies $\Q_\beta'(t)\le C_1(2-\beta)(\B(t)^2+\Q_\beta(t)^2)$ for all $\beta\in[3/2,2)$.
\end{proposition}

\begin{proof}
Inequality~\eqref{eq:Qgrowth} follows from Lemma~\ref{lem:approximation} by discarding the nonpositive terms. On each compact interval $[0,T_1]\subset[0,T_*)$, smoothness and~\eqref{eq:movingPDE} give $|w(t,x)|+|\partial_tw(t,x)|\le C_{T_1}|x|$. For fixed $1<\beta<2$ this bounds the differentiated integrand by $C_{T_1,\beta}|x|^{1-\beta}$. Differentiation under the integral gives $\Q_\beta\in C^1$ and $\Q_\beta'=\mathcal F_\beta(w)$.
\end{proof}

\section{Continuation at a simple or degenerate zero}\label{sec:globalproof}

The growth estimate for $\Q_\beta$ contains a positive multiple of $(2-\beta)\B^2$. Adding $(2-\beta)\B$ with a suitable coefficient cancels this term through~\eqref{eq:Bdamping}.

\begin{proposition}[Riccati estimate]\label{prop:riccati}
There are absolute constants $\lambda_0,C_*>0$ such that, under~\eqref{eq:mainhyp}, the locally Lipschitz function
\begin{equation}\label{eq:Hdefinition}
 H_\beta(t)=\Q_\beta(t)+\lambda_0(2-\beta)\B(t),
 \qquad \tfrac32\le\beta<2 ,
\end{equation}
satisfies, for $0\le t<T_*$,
\begin{equation}\label{eq:Hriccati}
 D^+H_\beta(t)\le C_*(2-\beta)H_\beta(t)^2 .
\end{equation}
At each fixed $t_0<T_*$,
\begin{equation}\label{eq:Hendpoint}
 \lim_{\beta\uparrow2}(2-\beta)H_\beta(t_0)=8\gamma,\qquad
 \gamma=-\omega_0'(a_0).
\end{equation}
\end{proposition}

\begin{proof}
Write $\nu=2-\beta$. The differentiability of $\Q_\beta$ and local Lipschitz continuity of $\B$ give
\[
 D^+H_\beta\le \nu\bigl[(C_1-\lambda_0c_0)\B^2+
 (C_1+\lambda_0C_0)\Q_\beta^2\bigr]
\]
by~\eqref{eq:Qgrowth} and~\eqref{eq:Bdamping}. Choose $\lambda_0=C_1/c_0$ and $C_*=C_1+\lambda_0C_0$. Since $0\le\Q_\beta\le H_\beta$, this proves~\eqref{eq:Hriccati}. Equation~\eqref{eq:subcritical-endpoint-limit} and $\nu^2\B(t_0)\to0$ give~\eqref{eq:Hendpoint}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Suppose the maximal smooth solution has finite lifespan $T_*$. Set
$m=8\gamma+1$ and $\delta_*=(4C_*m)^{-1}$. First choose $t_0<T_*$ with
$T_*-t_0<\delta_*$. At this fixed time,~\eqref{eq:Hendpoint} supplies an exponent $\beta\in[3/2,2)$ with $(2-\beta)H_\beta(t_0)\le 2m$. Keep this exponent fixed for $t_0\le t<T_*$.

Since $H_\beta$ is positive and locally Lipschitz,~\eqref{eq:Hriccati} gives
$\frac{d}{dt}(1/H_\beta)\ge-C_*(2-\beta)$ almost everywhere. Hence
\begin{equation}\label{eq:riccati-bound}
 H_\beta(t)\le
 \frac{H_\beta(t_0)}
 {1-C_*(2-\beta)H_\beta(t_0)(t-t_0)}
 \le 2H_\beta(t_0) \qquad (t_0\le t<T_*),
\end{equation}
because $2C_*m\delta_*=1/2$. Both terms in~\eqref{eq:Hdefinition} are nonnegative, and $\beta$ is fixed, so $\Q_\beta$ and $\B$ are bounded on $[t_0,T_*)$. Equation~\eqref{eq:interpolation} bounds $q_a$ there as well.

Lemma~\ref{lem:breakdown} gives an initial zero $\alpha_*$ for which
$q(t,X(t,\alpha_*))\ge 2/(T_*-t)$. By~\eqref{eq:mainhyp} and Lemma~\ref{lem:safe}, every initial zero other than $a_0$ has nonpositive strain throughout the smooth lifespan. Therefore $\alpha_*=a_0$, contradicting the bound on $q_a$. This proves global existence. Uniqueness follows from local well-posedness.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:two}]
Write $a_0$ for the negative crossing and $b_0$ for the positive crossing, with $a_0<b_0<a_0+2\pi$ on a lift of $\T$. As $f_0'=-\omega_0$, the primitive increases strictly from $a_0$ to $b_0$ and decreases strictly from $b_0$ to $a_0+2\pi$. Applying~\eqref{eq:strictmin} to $f_0$ at its minimum and to $-f_0$ at its minimum gives $H\omega_0(a_0)>0$ and $H\omega_0(b_0)<0$. The hypothesis of Theorem~\ref{thm:main} follows. The two arcs retain their signs under the flow, so $\B(t)=\frac12\|\omega(t)\|_{L^1(\T)}$ in this class.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:diffeomorphism}]
For $A>0$ and an increasing lift $\phi$ of a circle diffeomorphism,
$-A\phi'\sin\phi$ is the negative derivative of the periodic function
$A(1-\cos\phi)$. It has exactly two zeros, at $\phi=0,\pi\bmod 2\pi$,
with slopes $-A(\phi')^2$ and $A(\phi')^2$, respectively. Corollary~\ref{cor:two} applies.

Conversely, suppose $\omega_0$ has exactly two zeros, both simple, and has zero mean. Let $f$ be a periodic primitive of $-\omega_0$ with minimum $m$ at $a_0$ and maximum $M$ at $b_0$, ordered as above. Set $A=(M-m)/2$. Define $\phi$ by
\[
 f(x)=m+A(1-\cos\phi(x)),
\]
with $0\le\phi\le\pi$ on $[a_0,b_0]$ and $\pi\le\phi\le2\pi$ on $[b_0,a_0+2\pi]$, then extend by $\phi(x+2\pi)=\phi(x)+2\pi$. Away from the extrema,
$\phi'=f'/(A\sin\phi)>0$. Near $a_0$, nondegeneracy gives
$(f(x)-m)/(2A)=(x-a_0)^2g(x)$ for a smooth $g>0$.
The chosen branches give $\sin(\phi(x)/2)=(x-a_0)\sqrt{g(x)}$ on a neighborhood in the lifted coordinate. This defines $\phi$ smoothly there with positive derivative. Likewise, near $b_0$ write
$(M-f(x))/(2A)=(x-b_0)^2\widetilde g(x)$, where $\widetilde g>0$ is smooth. The identity
$\sin((\phi(x)-\pi)/2)=(x-b_0)\sqrt{\widetilde g(x)}$ gives smoothness and positive derivative across $b_0$. Thus $\phi$ induces an orientation-preserving circle diffeomorphism. Differentiation recovers~\eqref{eq:diffeo-data}.
\end{proof}

\subsection{The degenerate endpoint}\label{subsec:degenerate}

For $\gamma=0$, the first paper~\cite[Proposition~4.1]{Sun2026I} gives an exact dissipation identity for the critical moment. The subcritical estimate recovers its monotonicity and the resulting quantitative bound. At the minimum $a(t)$, $f_{xx}=0$ implies $f_{xxx}=0$ by Taylor's theorem. Hence $w(t,x)=O(|x|^3)$ and $\Omega(t,x)=O(|x|^4)$. Integration by parts now gives
\[
 \Q_2(t)=-\int_{-\pi}^{\pi}\sgn(x)\,w(t,x)\cot^2(x/2)\,dx
 =\int_{-\pi}^{\pi}\Omega(t,x)|\cot(x/2)|\csc^2(x/2)\,dx .
\]
The moving equation gives $\partial_t w=Q_ww-Uw_x=O(|x|^3)$, with a uniform bound on each compact time interval. Dominated convergence therefore gives $\Q_\beta(t)\to\Q_2(t)$ and
$\Q_\beta'(t)\to\Q_2'(t)$ as $\beta\uparrow2$. Equation~\eqref{eq:Qgrowth} yields $\Q_2'(t)\le0$.

At every maximum of $f$, the kernel formula~\eqref{eq:positivekernel} gives $\Pot\ge0$. Equations~\eqref{eq:fluxbound} and~\eqref{eq:primitivePDE} thus imply
$D^+\B\le 2\kappa P[u](t,a(t))$.
By~\eqref{eq:strain}, $q_a'=q_a^2/2-P[u](t,a(t))$.
Taking $\beta\uparrow2$ in~\eqref{eq:interpolation} gives
$q_a^2\le\B\Q_2/(2\pi^2)$. Consequently
$Z=\B+2\kappa q_a$ satisfies
$D^+Z\le\kappa q_a^2\le\kappa\Q_2(0)Z/(2\pi^2)$. Gr\"onwall's inequality yields
\begin{equation}\label{eq:degenerate-exp}
 \B(t)+2\kappa q_a(t)
 \le\bigl(\B(0)+2\kappa q_a(0)\bigr)
 \exp\!\left(\frac{\kappa\Q_2(0)}{2\pi^2}\,t\right)
 \qquad(t\ge0).
\end{equation}

\section{Examples}\label{sec:examples}

\subsection{Two non-antipodal simple crossings}\label{subsec:simple-example}

For $|\eta|<1/\sqrt{3}$, let
\[
 f_\eta(x)=(1-\cos x)(1+\eta\sin x),\qquad
 w_\eta(x)=-f_\eta'(x)=-\sin x-\eta\cos x+\eta\cos 2x .
\]
The function $f_\eta$ has its unique minimum at $0$, where $w_\eta'(0)=-1$.
To find its other critical points, put $r=\cot(x/2)$ on $(0,2\pi)$.
Then $f_\eta=2(1+r^2+2\eta r)/(1+r^2)^2$ and $f_\eta'=0$ precisely
when $r^3+3\eta r^2+r-\eta=0$. The derivative of this polynomial is
$3(r+\eta)^2+1-3\eta^2>0$, so it has one real root, which is simple.
If $\eta\ne0$, the root is nonzero and the crossings are non-antipodal. In that case $w_\eta$ cannot be odd about any point of the circle, since an odd
periodic function vanishes at both fixed points of its reflection.
Corollary~\ref{cor:two} applies to $Aw_\eta$ for every $A>0$.

The first paper also gives the family
\[
 w_c(x)=(1-\cos x)\bigl[c(1-\cos x)-\sin x\bigr](1+3c\sin x),
 \qquad |c|<\tfrac13.
\]
It has a cubic negative crossing at $0$ and a simple positive crossing at
$2\arccot c$. Its critical moment is finite. The explicit values
$q_a(0)=(1-3c^2)/2$, $\B(0)=2/(1+c^2)^2$, and $\Q_2(0)=4-8c^2$
give the exponential bound of the first paper
\cite[Theorem~1.1 and \S6.1]{Sun2026I}.

\subsection{Arbitrarily many crossings}\label{subsec:multiple}

The oscillatory perturbations in~\cite[\S6.2]{Sun2026I} have a degenerate
distinguished zero. To retain a simple crossing there, fix $A>0$, take an
even integer $N$, and set
\begin{equation}\label{eq:many}
 \begin{aligned}
  F(x)&=1-\cos x, &
  p_N(x)&=1+\frac{A}{N^2}\bigl(\cos Nx+\tfrac1{10}\sin Nx\bigr),\\
  f_N(x)&=F(x)p_N(x), &
  w_N(x)&=-f_N'(x).
 \end{aligned}
\end{equation}
For sufficiently large $N$ (depending on $A$), $p_N>0$ everywhere.
Then $f_N$ has its unique minimum at $0$, $-w_N'(0)=p_N(0)>0$, and
$Hw_N(0)>0$ by the fractional extremum principle. If $w_N(x)=0$ at
$x\ne0$, then $F'/F=\cot(x/2)$ gives
\[
  \left|\cot\frac{x}{2}\right|
    \le \frac{\|p_N'\|_\infty}{\min p_N}=O_A(N^{-1}).
\]
Consequently all other zeros approach $\pi$ uniformly as $N$ increases.
The product $F(p_N-1)$ has positive frequencies only at $N-1,N,N+1$,
with coefficients $O_A(N^{-2})$. Thus
$Hw_N=-\Lambda f_N=\cos x+O_A(N^{-1})$ uniformly, and $Hw_N(x)<0$
at every zero $x\ne0$ for sufficiently large $N$.
Theorem~\ref{thm:main} applies. These data also exclude odd symmetry. If $w_N$
were odd about some point, the corresponding reflection would preserve
$f_N$ and fix its unique minimum $0$. The sine term in $p_N$ gives
$f_N(-x)\ne f_N(x)$ for some $x$, ruling out that reflection.

To count crossings, write $x=\pi+s/N$. For fixed $s$, along even $N$,
\[
 \begin{aligned}
 \frac{Nf_N'(\pi+s/N)}{F(\pi+s/N)}
 &=-N\tan\!\left(\frac{s}{2N}\right)p_N(\pi+s/N)
   +A\bigl(-\sin s+\tfrac1{10}\cos s\bigr)\\
 &\longrightarrow -\frac{s}{2}
   +A\bigl(-\sin s+\tfrac1{10}\cos s\bigr).
 \end{aligned}
\]
Given an integer $m\ge1$, choose $A>(m+1)\pi$ and
$s_j=(j+\tfrac12)\pi$ for $j=0,\ldots,m$. The limiting values at these
points alternate in sign. For all sufficiently large even $N$, the same
holds for $f_N'(\pi+s_j/N)$. Each intervening interval then contains a
sign change of the trigonometric polynomial $w_N$. This gives at least
$m$ crossings in addition to the simple negative crossing at $0$.

\subsection{An interval of zeros}\label{subsec:plateau}

Fix $0<\theta_1<\theta_2<2\pi$ and $I=[\theta_1,\theta_2]$.
We construct a periodic primitive $f$ with a quadratic minimum at $0$
and a maximum plateau on $I$. Prescribe $g=f'$ to equal $x$ near $0$ in
a signed local coordinate. Extend $g$ smoothly with $g>0$ on
$(0,\theta_1)$ and $g<0$ on $(\theta_2,2\pi)$, tapering it to zero to
infinite order at both ends of $I$, and put $g=0$ on $I$. If the integrals of $|g|$ on the two branches differ, add a smooth
bump of the same sign in the interior of the branch with smaller
absolute integral to make $\int_{\T}g=0$. Its primitive $f$ is periodic and
has the stated extrema. The branches may be chosen asymmetric even
when $I$ is centered at $\pi$.

The zero set of $w=-g$ is exactly $\{0\}\cup I$. At the minimum,
$Hw(0)=-\Lambda f(0)>0$ and $-w'(0)=1$. At each point of the
plateau, $Hw=-\Lambda f<0$ by the strict fractional extremum principle
at a maximum. This gives a simple distinguished crossing and an interval
of passive zeros. Prescribing $g=x^{2k-1}$ near zero, $k\ge2$, gives a
minimum of order $2k$ and recovers the degenerate case
\cite[\S6.3]{Sun2026I}.

\section{Scope of the criterion}\label{sec:scope}

The singleton condition on $\Zp(\omega_0)$ identifies the transported
zero at which the primitive attains its minimum throughout the smooth
lifespan. When several zeros have positive initial strain, the
localization argument still selects a zero characteristic along which
the strain must diverge at a finite breakdown time. It does not
identify that characteristic with a global minimum. The sign of the two
primitive tails based there is then undetermined.

The mean-zero hypothesis also enters the proof of the minimum property.
If $\bar\omega$ is the spatial mean of $\omega$, then
$(Hu)_x=-(\omega-\bar\omega)$, and Cotlar's identity for
$H(\omega H\omega)$ has the additional term $\bar\omega^2/2$.
For a simple distinguished crossing the argument controls the flow on every finite time interval. The long-time growth of its higher Sobolev norms remains undetermined.

\printbibliography
\end{document}